\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage{amssymb,mathtools}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ga}{\gamma}
\newcommand{\LL}{\mathcal L}
\newcommand{\HH}{\mathcal H}
\newcommand{\DD}{\mathcal D}
\DeclareMathOperator{\tr}{tr}
\hypersetup{pdftitle={Quantitative Gaussian Simplex Stability at Small Positive Correlations},pdfauthor={Roy van Rijn}}
\title[Gaussian simplex stability at small correlations]{Quantitative Gaussian Simplex Stability\\at Small Positive Correlations}
\author{Roy van Rijn}
\subjclass[2020]{60G15, 49K21, 28A75}
\keywords{Gaussian noise stability, regular simplex, standard simplex conjecture, first moments}
\date{}
\begin{document}
\begin{abstract}
For each fixed number of cells $k\ge2$, we prove that the partition
defined by a centered regular simplex maximizes Gaussian noise stability
among equal-measure measurable $k$-cell partitions at sufficiently small
positive correlations $\rho$ in dimensions $d\ge k-1$. The noise stability
deficit is bounded below by a positive constant times $\rho$ times the
square of the summed Gaussian symmetric differences from the closest
simplex partition. The constant and the correlation threshold are
independent of the ambient dimension.
Zhang's first-moment theorem localizes near maximizers. To prove the
positive-correlation bound, we normalize arbitrary label changes by their
exact loss against the simplex's Ornstein--Uhlenbeck scores. A Gaussian
covariance estimate on the facets bounds the limiting first-moment
interaction, and a Hermite expansion controls all remaining directions
uniformly in the dimension.
\end{abstract}
\maketitle

\section{The main result}

Partition Gaussian space into $k$ cells of equal measure. When two
Gaussian observations have positive correlation, which partition makes
them most likely to have the same label? The Gaussian Standard Simplex
Conjecture predicts that the cells should be the winning regions of a
centered regular simplex \cite[Conjecture~1.4(i)]{IM}. We prove a
quantitative form of the comparison near zero correlation.

Write $\ga_d$ for standard Gaussian probability on $\R^d$, with density
$\phi_d$. For $0<\rho<1$ let
\[
 T_\rho f(x)=\int f(\rho x+\sqrt{1-\rho^2}\,y)\,d\ga_d(y),
 \qquad S_\rho(A)=\sum_i\int 1_{A_i}T_\rho1_{A_i}\,d\ga_d.
\]
Thus $S_\rho(A)$ is the probability of agreement. A measurable partition
$A=(A_1,\ldots,A_k)$ is \emph{balanced} when $\ga_d(A_i)=1/k$ for each
$i$. For $n=k-1$ and $d\ge n$, take the vertices $v_i$ of a centered
regular simplex in an $n$-dimensional subspace and define
\[
 T_i=\{x:v_i\cdot x\ge v_j\cdot x\text{ for every }j\}.
\]
For $k=3$ these are three $120^\circ$ sectors, with any remaining
coordinates unrestricted. We identify partitions up to Gaussian null
sets. The \emph{simplex orbit} consists of all such labeled partitions
in $\R^d$. Let
\[
 d_k(A)=\inf_{T'\ \text{in the simplex orbit}}
             \sum_i\ga_d(A_i\triangle T'_i).
\]
For fixed $T'$, this sum is twice the probability of different labels.

\begin{theorem}\label{thm:main}
For every integer $k\ge2$ there are constants $c_k>0$ and
$0<\rho_k<1$ such that in every dimension $d\ge k-1$ and for every
balanced measurable $k$-cell partition $A$,
\[
 S_\rho(T)-S_\rho(A)\ \ge\ c_k\rho\,d_k(A)^2
                 \qquad (0<\rho\le\rho_k).
\]
Equality of noise stabilities holds exactly on the simplex orbit.
\end{theorem}

The constants $c_k$ and $\rho_k$ may depend on $k$ and are left
unevaluated. The quantitative conclusion is the quadratic control of
label distance. If $d<k-1$, cylindrical extension to dimension $k-1$
gives the strict upper bound
$S_\rho(A)<S_\rho(T)$ for $0<\rho\le\rho_k$, with $T$ in dimension
$k-1$. The extended partition's cell moments cannot span that space.

Borell proved two-cell simplex optimality \cite{Borell}. For three cells,
Heilman and Tarter extended Heilman's fixed-dimensional result to all
dimensions \cite{Heilman14,HT}. Heilman later reached $\rho=0.1082$,
with a planar radial-mass deficit \cite[Theorem~1.5]{Heilman23}.
His 2026 preprint proves the balanced three-cell comparison for
$0<\rho\le2/5$ in every $d\ge2$ \cite[Theorems~1.2 and~A.1]{Heilman26}
and leaves stronger estimates of distance to the optimizer for
future work \cite[Section~1.4]{Heilman26}.

Theorem~\ref{thm:main} applies to every fixed cell count, including
$k\ge4$. Its deficit controls the full Gaussian label distance to the
simplex orbit, with both constants uniform in the ambient dimension.
This is the Gaussian problem underlying low-influence Plurality Is
Stablest \cite{IM}.

\subsection*{How the comparison works}
The coefficient of $\rho$ in $S_\rho(A)$ is the sum of squared Gaussian
cell moments. Zhang proved that the simplex maximizes this coefficient
for every cell count \cite{Zhang}. We include the covariance argument
for that theorem with attribution. It implies that competitors with
stability at least $S_\rho(T)-o(\rho)$ approach the simplex orbit as
$\rho\downarrow0$. An absolute $O(\rho^2)$ error estimate gives too
little information once the competitor is extremely close.

For the local comparison, keep the simplex scores $T_\rho1_{T_i}$
fixed while changing labels. The exact stability change is the quadratic
interaction of the changes minus twice their score loss. Across a facet,
the two corresponding scores agree, and the slope of their difference
is asymptotic to $\rho\ell$, where $\ell$ is the distance between the two
cell moments. The leading cost of moving a thin strip of width $h$ is
therefore $\rho\ell h^2/2$ per unit Gaussian surface area. This gives the scale for
arbitrary changes, even those with no smooth boundary. A bound on the
Gaussian tails and the same strip estimate yield limiting densities on
the simplex facets. Aligning the cell moments removes infinitesimal
rotations. The conditional Gaussian covariance on each convex facet
then bounds the limiting ratio of interaction to score loss by
$2-2/k$ (Proposition~\ref{prop:local}). All higher Hermite degrees
contribute a uniformly smaller error, including in directions
orthogonal to the simplex. Proposition~\ref{prop:obstruction} exchanges
two remote balls to explain why the first-moment deficit cannot replace
the exact score loss in this local argument.

\section{First moments and uniform localization}\label{sec:alignment}

Use $E=\one^\perp\subset\R^k$, the projection $P=I-\one\one^T/k$,
and the reference covariance $Q_*=P/n$. For a partition let $B$ be the
matrix with rows $b_i=\int_{A_i}x\,d\ga_d(x)$ and put
$W_1(A)=\norm B_F^2$, where $\norm{\cdot}_F$ denotes the Frobenius norm.
The sum of the rows is zero. Write
\[
 F=\frac{(\E\max_{i\le k}Z_i)^2}{n},
\]
where the $Z_i$ are independent standard normals.

\begin{proposition}\label{prop:zhang}
For every balanced partition, $W_1(A)\le F$. Equality holds exactly on
the simplex orbit when $d\ge n$, and the inequality is strict for $d<n$
\cite[Theorem~1]{Zhang}. Moreover, for $d\ge n$, the label distance to
the simplex with moment matrix closest to $B$ tends to zero as
$W_1(A)\to F$, uniformly in $d$.
\end{proposition}

\begin{proof}
We present Zhang's covariance comparison \cite[Sections~2--5]{Zhang}
with an additive parametrization. We then derive the uniform
localization using compactness of the normalized covariances and
a linear score estimate.
For $Q\succeq0$ with $Q\one=0$ let
\[
 C(Q)=\inf_{\lambda\in\R^k}
 \left\{\frac{1}{k}\sum_i\lambda_i+
                      \E\max_i(Y_i-\lambda_i)\right\},\qquad
 Y\sim N(0,Q).
\]
It is nonnegative (the maximum dominates the average), homogeneous
of degree $1/2$, and continuous even at singular
$Q$. Coupling the scores via the same standard Gaussian bounds the
change of the objective uniformly in $\lambda$ by the expected norm
of the score change. For $Q$ positive on $E$, represent $Y=Mx$ in
dimension $n$ with $MM^T=Q$. On the gauge $\sum_i\lambda_i=0$ the
objective is at least $-\min_i\lambda_i$, hence a minimizer exists.
Differentiation in the prices gives equal masses, since ties have
measure zero. Each pair of winning cells has a genuine facet:
the map $x\mapsto Mx$ is onto $E$, so each prescribed strict ordering
between the tied pair and the remaining labels occurs on a relatively
open portion of their tie plane. Any two minimizing price vectors
give the same winners almost everywhere, by testing the balanced
assignment of one vector against the objective of the other. Different
price differences for a pair would shift its cutoff and change the
winner on an open set where the other scores are lower. Thus the
normalized minimizer is unique, and it varies continuously with $M$
by coercivity and continuity of the objective.

Let $\ell_{ij}$ be the distance between score sites and $A_{ij}$ the
Gaussian area of their winning facet. Let $L$ be the graph Laplacian
on the labels with weights $w_{ij}=A_{ij}/\ell_{ij}$. Gaussian
integration by parts gives the winning moment matrix $LM$, since the
outward normal for cell $i$ on its facet with $j$ is
$(M_j-M_i)/\ell_{ij}$. The boundary integral on a bounding sphere
tends to zero. Evaluating the score at the balanced winners gives
\[
 C(Q)=\tr(LQ)=\sum_{i<j}w_{ij}\ell_{ij}^2,\qquad
 dC(Q)[H]=\tfrac12\tr(LH).
\]
For the derivative write $H=MKM^T$ with $K$ symmetric and vary the
sites by $M(I+tK)^{1/2}$. Differentiation at the unique minimizing
prices gives the envelope derivative from the winning moments.
Indeed, the difference of the minimum values is bounded using the
minimizing price vector at each endpoint, and the two derivatives
agree in the limit by continuity of the prices and nullity of ties.

At $Q_*$ the scores have the law of
$(Z_i-\overline Z)/\sqrt n$, so $C(Q_*)=\sqrt F$.
Symmetry gives $L_*=\sqrt F P$. Thus the regular score partition has
moment Gram matrix $L_*Q_*L_*=FQ_*$, and its sum of Gaussian facet
areas is $S_*=\sqrt{nF/2}$. The Gaussian multi-bubble theorem
\cite[Theorem~1.1]{MN} in dimension $n$ gives
$\sum_{i<j}A_{ij}\ge S_*$ for the balanced winners. The perimeter counts
each interface once. For $k=2$ the trace-one covariance is already
$Q_*$, so the following comparison is immediate in that case.

For centered trace-one $Q$ and $s>0$, put $g(s)=C(Q+sQ_*)^2$.
The derivative formula and weighted Cauchy--Schwarz give
\[
 g'(s)=C(Q+sQ_*)\frac{\tr L}{n}
 \ \ge\ \frac{2}{n}\left(\sum_{i<j}A_{ij}\right)^2\ \ge F.
\]
If $Q\ne Q_*$ the first inequality is strict: all weights are positive,
and equal pair distances of centered sites would give a scalar multiple
of $P$. By homogeneity and the derivative at $Q_*$,
$g(s)=Fs+F+o(1)$ as $s\to\infty$. Hence $g(s)-Fs$ increases to $F$,
and continuity at zero proves $C(Q)^2\le F$, strictly off $Q_*$.

Using the labels of $A$ as a balanced assignment gives
$W_1(A)\le C(BB^T)$. When $W_1(A)>0$, scaling gives
$\sqrt{W_1(A)}\le C(BB^T/W_1(A))\le\sqrt F$.
If $W_1(A)=F$, the covariance is regular and equality in the assignment
requires the original labels to be the regular winners almost
everywhere. The prices are equal by symmetry and the winning labels
are unique off the pair planes. The regular Gram matrix has rank $n$,
which excludes equality for $d<n$.

For the uniform localization, the centered trace-one covariance set is compact.
If $W_1(A)\to F$, the last bounds and strict optimality of $Q_*$ force
$BB^T\to FQ_*$, independently of $d$. Every matrix with Gram matrix
$FQ_*$ is the moment matrix of a simplex. If $B_*$ is closest to $B$
among these matrices, singular value decomposition gives
$\norm{B-B_*}_F^2=\sum_{j=1}^{n}(s_j(B)-\sqrt{F/n})^2\to0$.
Here the singular values are padded by zeros when needed, and $d\ge n$
permits completion of the right singular vectors.

For later use, the linear score regret against the winners of $B_*$
is exactly
\begin{equation}\label{eq:linear-regret}
 \int(\max_i b_i^*\cdot x-b_{I_A(x)}^*\cdot x)\,d\ga_d(x)
    =F-\ip{B_*}{B}_F=\tfrac12(F-W_1(A)+\norm{B-B_*}_F^2),
\end{equation}
where $I_A$ is the label assigned by $A$. The mass where the top two
regular scores differ by at most $u>0$ is at most $C_k u$, by a union
bound over nondegenerate one-dimensional Gaussian pair differences.
If the integral in \eqref{eq:linear-regret} is $r$, the changed-label
mass is at most $C_k u+r/u$. This proves uniform localization.
\end{proof}

\section{The aligned facet inequality}\label{sec:interface}

Identify the simplex span with $E$ and write $x\in E$ for the active
coordinates. If $e_i$ are the coordinate vectors in $\R^k$, the regular
moment rows are $b_i^*=aPe_i$ with $a=\sqrt{F/n}$. Put
$p_{ij}=e_i-e_j$, $n_{ij}=p_{ij}/\sqrt2$, and $\ell=\sqrt2a$. The pair
plane $H_{ij}$ is $n_{ij}^{\perp}$ in $E$, the common facet is
$F_{ij}=T_i\cap T_j$ in $E$, and $d\nu_{ij}=\phi_n\,d\mathcal H^{n-1}$ on
$H_{ij}$, where $\mathcal H^{n-1}$ is Hausdorff measure. The common facet
area $v=\nu_{ij}(F_{ij})$ satisfies $\ell=kv$: Gaussian flux gives
$b_i^*=v\sum_{j\ne i}n_{ij}=kvPe_i/\sqrt2$.

For facet densities $f=(f_{ij})_{i<j}$ in
$\HH=\bigoplus_{i<j}L^2(F_{ij},\nu_{ij})$, set $f_{ji}=-f_{ij}$.
Call them balanced if $\sum_{j\ne i}\int f_{ij}\,d\nu_{ij}=0$ for
every $i$. Define the moment matrix $\DD f$ by
$(\DD f)_i=\sum_{j\ne i}\int x f_{ij}\,d\nu_{ij}$. Its rows lie in
$E$ and sum to zero, so we view $\DD f$ as an operator $E\to E$.
In the local comparison, choosing the closest simplex moment matrix
makes the active moment difference orthogonal to infinitesimal rotations.
This leaves a symmetric operator on $E$, as shown in
Section~\ref{sec:comparison}.

\begin{lemma}\label{lem:interface}
For balanced $f$ with $\DD f$ symmetric,
\[
 \norm{\DD f}_F^2\ \le\ (1-1/k)\ell\norm f_\HH^2.
\]
\end{lemma}

\begin{proof}
Put $H=\DD f$. By symmetry under permutations preserving the unordered
pair, the mean of $x$ under $\nu_{ij}/v$ on $F_{ij}$ is
$\alpha P(e_i+e_j)$ for a constant $\alpha$ common to the pairs. The
mean of $p_{ij}^THx$ is therefore $\alpha(H_{ii}-H_{jj})$. These mean
terms cancel when paired with the densities by balance.

The covariance of the Gaussian on the pair plane conditioned on
$F_{ij}$ is bounded by the identity on the plane. Indeed, in plane
coordinates its log moment generating function is
$|u|^2/2+\log Z(u)-\log Z(0)$, where
$Z(u)=\int_{F_{ij}}\phi_{n-1}(x-u)\,dx$. The Gaussian integrand with
the facet indicator is jointly log concave, so $Z$ is log concave by
Prékopa's marginal theorem \cite[Theorem~6]{Prekopa}. Differentiate
twice at zero. If $n=1$ the pair plane is a point and the covariance
is zero.

Writing $\Pi_{ij}$ for projection onto $H_{ij}$, Cauchy--Schwarz after
subtracting the means gives
\[
 \norm H_F^2=\sum_{i<j}\int f_{ij}\,p_{ij}^{T}Hx\,d\nu_{ij}
 \le \norm f_\HH
      \left(v\sum_{i<j}|\Pi_{ij}Hp_{ij}|^2\right)^{1/2}.
\]
The unprojected sum is $k\norm H_F^2$, since
$\sum_{i<j}p_{ij}p_{ij}^T=kP$. The removed sum is
$\tfrac12\sum_{i<j}(p_{ij}^THp_{ij})^2$. If $J$ is the matrix with
entries $J_{ij}=p_{ij}^THp_{ij}$ and zero diagonal, then
$H=-PJP/2$ by centering. The removed sum is at least $\norm H_F^2$
because
\[
 \norm H_F^2=\tfrac14\norm{PJP}_F^2\le\tfrac14\norm J_F^2
             =\tfrac12\sum_{i<j}J_{ij}^2 .
\]
The projected sum is therefore at most $(k-1)\norm H_F^2$. Squaring
the Cauchy--Schwarz estimate and using $v=\ell/k$ proves the claim,
with the case $H=0$ immediate.
\end{proof}

\section{Exact score loss and weighted transfer bounds}\label{sec:tails}

Put $\sigma=\sqrt{1-\rho^2}$ and
$U_{\rho,ij}=T_\rho(1_{T_i}-1_{T_j})$. In coordinates
$x=z+tn_{ij}$, $z\in H_{ij}$, let $\kappa=\phi_1(0)$; then
\[
 d\ga_n=\phi_1(t)dt\,d\ga_{n-1}(z),\qquad
 d\nu_{ij}=\kappa\,d\ga_{n-1}(z).
\]
For $n=1$, $\ga_0$ is unit mass on the pair plane.

\begin{lemma}\label{lem:margin}
There is $c_T>0$ such that for every $0<\rho<1$ and $x\in T_i$,
\begin{equation}\label{eq:saturated-margin}
 U_{\rho,ij}(x)\ge c_T\min\{\rho n_{ij}\cdot x/\sigma,1\}.
\end{equation}
Also $U_{\rho,ij}=0$ on $H_{ij}$ and
$\nabla U_{\rho,ij}/\rho\to b_i^*-b_j^*$ locally uniformly as
$\rho\downarrow0$.
\end{lemma}

\begin{proof}
The transposition of vertices $i,j$ is reflection $G$ in $H_{ij}$.
Cone scaling, with $m=\rho x/\sigma$, gives
\[
 U_{\rho,ij}(x)=\int_{T_i}[\phi_n(y-m)-\phi_n(Gy-m)]dy,
 \qquad \frac{\phi_n(Gy-m)}{\phi_n(y-m)}=e^{-2m_Ny_N}.
\]
Here the subscript $N$ denotes the $n_{ij}$ component.
For $m\in T_i$ the integrand is nonnegative. Fix a ball $D$ in the
interior of $T_i$ on which every $u\in D$ has $u\cdot n_{ij}\ge a>0$,
and set $p=\ga_n(D)>0$. Since $m+D\subset T_i$, restriction to the
translated ball gives
$p(1-e^{-2am_N})\ge p(1-e^{-2a})\min\{m_N,1\}$.
Choose constants common to the finitely many pairs. Reflection also
gives exact vanishing on the entire pair plane.

The Mehler kernel relative to $\ga_n\otimes\ga_n$ is
\begin{equation}\label{eq:mehler}
 M_\rho(x,y)=(1-\rho^2)^{-n/2}
 \exp\!\left(\frac{2\rho x\cdot y-\rho^2(|x|^2+|y|^2)}{2(1-\rho^2)}\right).
\end{equation}
Its value and correlation derivative at zero are $1$ and $x\cdot y$.
Also $\rho^{-1}\nabla_x M_\rho=(y-\rho x)M_\rho/(1-\rho^2)$ tends
to $y$ uniformly on compact products. For $x$ in a fixed compact
set and $\rho$ small it is bounded by a constant times
$(1+|y|)e^{|y|^2/16}$. Integrating gives the locally uniform gradient
limit for the scores.
\end{proof}

In the active space let $0\le h_{ij}\le1$ be supported in $T_i$
for $i\ne j$, and set $e_i=\sum_{j\ne i}(h_{ji}-h_{ij})$.
For actual label changes $h_{ij}=1_{T_i\cap A_j}$ and
$e_i=1_{A_i}-1_{T_i}$. Define the score loss by
\begin{equation}\label{eq:regret-cost}
 L_\rho(h)=\sum_{i\ne j}\int U_{\rho,ij}h_{ij}d\ga_n
 \ge c_T\rho\sum_{i\ne j}\int\min\{n_{ij}\cdot x,1\}h_{ij}d\ga_n,
\end{equation}
because $\min\{\rho t/\sigma,1\}\ge\rho\min\{t,1\}$.
The loss of a partition is denoted by $\LL_\rho(A;T)$, and is
positive whenever $A\ne T$ modulo null sets. In dimension $d>n$ the
scores still depend only on the active coordinates, so the full loss
is the integral of the slice losses against the transverse Gaussian.

\begin{lemma}\label{lem:weighted}
Let $w(x)=(1+|x|^2)e^{|x|^2/16}$. Uniformly over unit vectors $u$
and measurable $0\le h\le1$ supported in $t=u\cdot x\ge0$,
\begin{equation}\label{eq:weighted-tail}
 \left(\int_{|x|>R}wh\,d\ga_n\right)^2
 \le\beta(R)\int\min\{t,1\}h\,d\ga_n\qquad(R\ge2),
\end{equation}
where $\beta(R)\to0$. There is a finite constant for the same estimate
without the tail restriction.
\end{lemma}

\begin{proof}
For $t\ge1$, Cauchy--Schwarz gives the square bound
$\int_{|x|>R}w^2d\ga_n$ times the mass, which is its cost.
For $0\le t<1$ write $x=z+tu$ and
$m(z)=\int_0^1h(z+tu)\phi_1(t)dt$.
Every density $v\le\kappa$ on the positive halfline with mass $m$
satisfies
\[
 \int tv(t)dt=\int_0^\infty\int_s^\infty v(t)dt\,ds
 \ge\int_0^{m/\kappa}(m-\kappa s)ds=\frac{m^2}{2\kappa}.
\]
Thus
\begin{equation}\label{eq:bathtub}
 m(z)^2\le2\kappa\int_0^1t h(z+tu)\phi_1(t)dt.
\end{equation}
In the tail, $|z|>\sqrt{R^2-1}$ and
$w(z+tu)\le2e^{1/16}(1+|z|^2)e^{|z|^2/16}$.
Apply Cauchy--Schwarz in $z$ and \eqref{eq:bathtub}.
The two remaining factors are the tails of $w^2$ against $\ga_n$ and
of $(1+|z|^2)^2e^{|z|^2/8}$ against $\ga_{n-1}$. Both vanish.
For $n=1$ the second tail is empty. Omitting tail restrictions gives
the global constant.
\end{proof}

\begin{lemma}\label{lem:kernel}
For $0<\rho\le1/16$, $K_\rho=(M_\rho-1)/\rho$ satisfies
\begin{equation}\label{eq:kernel-weight}
 |K_\rho(x,y)|\le Cw(x)w(y).
\end{equation}
It converges to $x\cdot y$ uniformly on compact products.
\end{lemma}

\begin{proof}
Use $K_\rho=\int_0^1\partial_rM_r|_{r=s\rho}ds$.
The derivative is a quadratic polynomial with bounded coefficients
times $M_r$, and \eqref{eq:mehler} gives
$M_r\le C\exp[(|x|^2+|y|^2)/34]$ on this range.
The weight $w(x)w(y)$ dominates their product. The derivative at zero
gives the compact limit.
\end{proof}

In any dimension let $\Pi_0$ be projection onto constants and write
$\widetilde Q_\rho(e)=\sum_i\langle e_i,(T_\rho-\Pi_0)e_i\rangle$,
with the inner product in the ambient Gaussian $L^2$ space.
For balanced $A$ and $T$, each $e_i$ has mean zero.
Expanding $S_\rho(A)$ about $T$ gives
\begin{equation}\label{eq:comparison}
 S_\rho(A)-S_\rho(T)=\widetilde Q_\rho(e)-2\LL_\rho(A;T).
\end{equation}

\begin{corollary}\label{cor:exterior}
For active transfers as above, uniformly for $0<\rho\le1/16$ and $R\ge2$,
\begin{equation}\label{eq:tv-tail}
 \left(\sum_i\int_{|x|>R}w|e_i|d\ga_n\right)^2
 \le C_k\beta(R)L_\rho(h)/\rho.
\end{equation}
The same estimate holds with no tail restriction and a finite
constant. Both estimates also hold with $\sum_{i\ne j}h_{ij}$
in place of $\sum_i|e_i|$.
\end{corollary}

\begin{proof}
Sum Lemma~\ref{lem:weighted} over ordered transfers and use
\eqref{eq:regret-cost} and $\sum_i|e_i|\le2\sum_{i\ne j}h_{ij}$.
\end{proof}

\section{Limits of measurable transfers}\label{sec:compactness}

The next proposition converts arbitrary small label changes, including
averages of changes in higher dimension, into densities on the facets.

\begin{proposition}\label{prop:compactness}
Let $\rho_m\to0$ through positive values and let $h^{(m)}$ be active
transfers as in Section~\ref{sec:tails}, with induced changes
$e_i^{(m)}$ of mean zero. Suppose $s_m^2=L_{\rho_m}(h^{(m)})/\rho_m$
is positive and tends to zero. Along a subsequence there are balanced
facet densities $f\in\HH$ such that
\[
 \frac{\ell}{2}\norm f_\HH^2\le1,\qquad
 s_m^{-1}\int x e_i^{(m)}(x)d\ga_n(x)\longrightarrow(\DD f)_i.
\]
\end{proposition}

\begin{proof}
First we control the tails so that the normalized transfers retain
their masses and first moments. We then show that they concentrate
on the facets with no junction mass. Finally, we pass the sharp
one-sided normal cost to the limiting densities.

\smallskip\noindent\emph{Control of the tails.}
Normalize the signed measures by $\mu_{m,i}=e_i^{(m)}\ga_n/s_m$.
Corollary~\ref{cor:exterior} bounds their weighted total variations and
gives the uniform tail bound
\begin{equation}\label{eq:normalized-tightness}
 \sup_m\sum_i\int_{|x|>R}w\,d|\mu_{m,i}|
       \le C\sqrt{\beta(R)}\longrightarrow0.
\end{equation}

\smallskip\noindent\emph{The limiting measures lie on facets.}
On each whole pair plane define
\begin{equation}\label{eq:theta}
 \theta_{m,ij}(z)=\frac1{s_m\kappa}
                  \int_0^\infty h_{ij}^{(m)}(z+tn_{ij})\phi_1(t)dt.
\end{equation}
These nonnegative densities are bounded in $L^2(\nu_{ij})$.
For the normal integral over $t<1$ use \eqref{eq:bathtub}; the square
of its part over $t\ge1$ is bounded by a constant times that mass.
Their sum is controlled by $\int\min\{t,1\}h\phi_1dt$.
Equation~\eqref{eq:regret-cost} proves the claim after division by
$s_m^2$. Pass simultaneously to weak limits $\theta_{ij}\ge0$.

For every fixed $b>0$, \eqref{eq:regret-cost} gives
\begin{equation}\label{eq:far-normal}
 s_m^{-1}\int_{t\ge b}h_{ij}^{(m)}d\ga_n\le C_bs_m\to0.
\end{equation}
For a compact continuous test function, its value at $z+tn_{ij}$ can
therefore be replaced by its value at $z$: use uniform continuity for
$t<b$, bounded normalized mass, and then let $b\downarrow0$.
Thus the ordered measures converge to $\theta_{ij}\nu_{ij}$.
Their support is in $F_{ij}$, since any compact subset of
$H_{ij}\setminus F_{ij}$ has positive distance from $T_i$ and requires
a fixed normal displacement. Junctions are plane-null sets and acquire
no mass from these $L^2$ densities; there are no junctions when $n=1$.

Put $f_{ij}=\theta_{ji}-\theta_{ij}$ for $i<j$ and extend
antisymmetrically. Here $H_{ji}=H_{ij}$ and $n_{ji}=-n_{ij}$, so both
ordered limits use the same surface measure. Then
\begin{equation}\label{eq:measure-limit}
 \mu_{m,i}\rightharpoonup\mu_i
       =\sum_{j\ne i}f_{ij}\nu_{ij}|_{F_{ij}}.
\end{equation}
The weighted tails allow passage to the limit in masses and first moments.
The zero means give balance and the limiting moments are the rows of $\DD f$.

\smallskip\noindent\emph{The sharp normal cost.}
Fix a compact tangential cutoff $0\le\chi\le1$ and $0<b<1$.
On the compact normal cylinder over $\operatorname{supp}\chi$,
exact vanishing on the pair plane and local gradient convergence give
\[
 U_{\rho_m,ij}(z+tn_{ij})\ge\rho_m(\ell-o(1))t
 \qquad(0\le t\le b)
\]
The error is relative to $t$, even for transfers much thinner than
$\rho_m$. Write
$m_{m,ij}^b(z)=\int_0^b h_{ij}^{(m)}(z+tn_{ij})\phi_1(t)dt$.
The density bound is
\[
 \int_0^b t h_{ij}^{(m)}(z+tn_{ij})\phi_1(t)dt
       \ge\frac{(m_{m,ij}^b(z))^2}{2\kappa}.
\]
Discard nonnegative loss outside the cylinders and divide by
$\rho_ms_m^2=L_{\rho_m}(h^{(m)})$ to obtain explicitly
\[
 1\ge\frac{\ell-o(1)}2\sum_{i\ne j}
       \int\chi(z)\left(\frac{m_{m,ij}^b(z)}{s_m\kappa}\right)^2d\nu_{ij}(z).
\]
The truncated densities have the same weak $L^2$ limits as
\eqref{eq:theta}: their omitted normalized mass tends to zero by
\eqref{eq:far-normal}, and their $L^2$ norms stay bounded.
Approximation of $L^2$ tests by bounded tests justifies this passage.
Weak lower semicontinuity and exhaustion by the cutoffs give
\begin{equation}\label{eq:ordered-liminf}
 1\ge\frac\ell2\sum_{i\ne j}\norm{\theta_{ij}}_{L^2(\nu_{ij})}^2
       \ge\frac\ell2\norm f_\HH^2.
\end{equation}
The last step uses $(\theta_{ji}-\theta_{ij})^2\le
\theta_{ij}^2+\theta_{ji}^2$. The factor is exactly $\ell/2$ because
$d\nu_{ij}=\kappa\,d\ga_{n-1}$.
\end{proof}

\section{The comparison in every dimension}\label{sec:comparison}

For a given $A$, choose the reference simplex $T$ with moment matrix
closest to $B$. Rotate its active space to $E$ and write the ambient
space as $E\oplus\R^{d-n}$, with points $(x,z)$. As a map
$E\oplus\R^{d-n}\to E$, the moment difference $B-B_*$ has a symmetric
active block $E\to E$ and a zero transverse block. To see this,
differentiate squared distance at the closest matrix along orthogonal
rotations. Active rotations give all skew matrices on $E$ as tangent
vectors. Rotations mixing $E$ and $E^\perp$ give every centered
transverse block, because $B_*$ is $a$ times the identity on $E$.
Orthogonality to these directions gives the two assertions.

\begin{proposition}\label{prop:local}
For each $0<c<2/k$ there are $\eta,\rho_0,C>0$ depending only on $k,c$
such that every balanced $A$ in $d\ge n$ with $d_k(A)<\eta$ satisfies,
for $0<\rho\le\rho_0$ and the closest moment reference $T$,
\[
 S_\rho(T)-S_\rho(A)\ \ge\ c\LL_\rho(A;T)\
                         \ge\ C\rho\,d_k(A)^2.
\]
\end{proposition}

\begin{proof}
Consider a sequence with $d_k(A)\to0$ and $\rho\to0$, allowing the
dimension to vary. Its aligned label distance tends to zero. Indeed,
choose simplices $T^0$ approaching $A$ in label measure. Projection of
each indicator difference onto the first Hermite degree shows
\[
 \norm{B-B_{T^0}}_F^2\le\sum_i\ga_d(A_i\triangle T_i^0),\qquad
 \norm{B_*-B_{T^0}}_F\le 2\norm{B-B_{T^0}}_F .
\]
By \eqref{eq:linear-regret} the score regret of $T^0$ against $B_*$
is $\tfrac12\norm{B_*-B_{T^0}}_F^2$. The same Gaussian strip bound
therefore makes the label distance from $T^0$ to $T$ tend to zero,
uniformly in $d$.

We can restrict to $A\ne T$. Put $s^2=\LL_\rho(A;T)/\rho>0$.
By Lemma~\ref{lem:kernel}, $|U_{\rho,ij}(x)|/\rho\le C_k w(x)$
because the score difference has zero constant term. The changed-label
mass tends to zero and $w$ is integrable in the fixed active space,
so $s\to0$. Average the transfers $h_{ij}(x,z)$ over $z$. These
averages retain their cost, take values in $[0,1]$, and are supported
in $T_i$. Proposition~\ref{prop:compactness} then gives balanced facet
densities $f$, with $\ell\norm f_\HH^2\le2$. The active first moments
of $e/s$ converge to $\DD f$, which is symmetric by the moment
alignment.

Write $u_{i,p,q}$ for the component of $e_i/s$ of Hermite degree
$p$ in $x$ and $q$ in $z$. Since $T_\rho$ multiplies this component by
$\rho^{p+q}$, the interaction in \eqref{eq:comparison} is
\[
 \frac{\widetilde Q_\rho(e)}{\rho s^2}
   =\sum_{i,\,p+q\ge1}\rho^{p+q-1}\norm{u_{i,p,q}}_2^2 .
\]
The projection onto constants removes degree zero. The transverse
first-degree component $u_{i,0,1}$ vanishes by the alignment of $B_*$.
We bound the terms of total degree at least two by an estimate in the
fixed active space.

Set $J_i(z)=s^{-1}\int w(x)|e_i(x,z)|\,d\ga_n(x)$.
Apply Corollary~\ref{cor:exterior} in each slice and integrate in $z$.
Since $w\ge1$, Cauchy--Schwarz in $z$ also bounds the changed mass:
\begin{equation}\label{eq:distance-cost}
 \sum_i\norm{J_i}_2^2\le C_k,\qquad
 \sum_i\ga_d(A_i\triangle T_i)\le s\sum_i\norm{J_i}_2\le C_k s.
\end{equation}
The $L^2$ norms of $J_i$ are taken in the transverse Gaussian space.

For $r=1/16$ the active Mehler kernel satisfies
$M_r(x,y)\le C_k w(x)w(y)$ by \eqref{eq:mehler}. Consequently,
\[
 \sum_{i,p,q} r^p\norm{u_{i,p,q}}_2^2
 =\sum_i\int\big\langle e_i(\cdot,z)/s,
                 T_r(e_i(\cdot,z)/s)\big\rangle_{L^2(\ga_n)}
            d\ga_{d-n}(z)
 \le C_k\sum_i\norm{J_i}_2^2.
\]
In $\widetilde Q_\rho(e)/(\rho s^2)$ the weight of a term of total
degree $p+q\ge2$ is
$\rho^{p+q-1}\le \rho r^{p+q-2}\le(\rho/r^2)r^p$ for $\rho\le r$.
Thus these terms together are $O_k(\rho)$, uniformly in $d$.
Only the active first moments survive in the limit.
Along the extracted subsequence, Lemma~\ref{lem:interface} gives
\[
 \frac{\widetilde Q_\rho(e)}{\LL_\rho(A;T)}
      \longrightarrow\norm{\DD f}_F^2\le 2(1-1/k).
\]
If the claimed first inequality failed for every $\eta,\rho_0$, we
could choose a sequence as above with interaction divided by loss
greater than $2-c$, by \eqref{eq:comparison}. Its limit contradicts
$c<2/k$. Choose $\rho_0\le r$. The second inequality follows from
\eqref{eq:distance-cost}, whose constant is uniform on this range.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For any balanced partition, the Hermite expansion gives
\[
 S_\rho(A)=\frac1k+\rho W_1(A)+R_\rho(A),\qquad
 0\le R_\rho(A)\le(1-1/k)\rho^2 .
\]
Fix the neighborhood $d_k(A)<\eta$ from Proposition~\ref{prop:local}.
Outside it, uniform localization in Proposition~\ref{prop:zhang}
gives a constant $\epsilon>0$ with $F-W_1(A)\ge\epsilon$. There the
Hermite estimate gives $S_\rho(T)-S_\rho(A)\ge\rho\epsilon/2$ for all
sufficiently small $\rho$. Since $d_k(A)\le2$, this gives the required
quadratic bound outside the neighborhood. Proposition~\ref{prop:local}
gives it inside. For fixed $d$ the simplex orbit is compact in label
distance: the orthogonal group is compact and convergence of rotations
gives convergence of labels off the limiting pair planes. Hence zero
distance is equivalent to being a simplex partition.
\end{proof}

\section{A tail example}

The first-moment deficit localizes near maximizers, but the local
stability bound uses a different scale. An exchange far inside two
cells explains why.

\begin{proposition}\label{prop:obstruction}
Fix $k\ge2$ and $0<\rho<1$. There is no $c(\rho)>0$ such that
\[
 S_\rho(T)-S_\rho(A)\ge c(\rho)\rho\,[F-W_1(A)]
\]
for all balanced partitions with positive first-moment deficit, even in
arbitrarily small Gaussian-measure neighborhoods of $T$ in $\R^{k-1}$.
\end{proposition}

\begin{proof}
Choose a unit direction $v$ strictly inside $T_i$ and a distinct label
$j$. Let $G$ reflect in $H_{ij}$. For large $R$, the ball
$E_R=B(Rv,1)$ lies in $T_i$, and $GE_R\subset T_j$ has the same
mass $p_R$. Exchange the two balls. This gives a balanced partition
$A_R$ approaching $T$. Put
$a_R=\int_{E_R}n_{ij}\cdot x\,d\ga_n$; then
$a_R\ge(Rn_{ij}\cdot v-1)p_R$ and $a_R\to0$.
The two moment changes are $-2a_Rn_{ij}$ and $2a_Rn_{ij}$, so
\[
 F-W_1(A_R)=4\ell a_R-8a_R^2\ge2\ell a_R>0
\]
for large $R$. Only points in the two balls change labels; agreement can
change only if at least one observation lies there. Hence
$|S_\rho(T)-S_\rho(A_R)|\le4p_R$. Dividing by the displayed
positive deficit times $\rho$ gives a ratio tending to zero.
\end{proof}

For these remote changes, linear score loss grows like distance times
mass, while OU score loss saturates. Normalization by the latter keeps
their cost in the compactness argument, without restricting their size
or location.

\paragraph{AI assistance and review.}
ChatGPT (OpenAI) assisted with mathematical arguments, literature checks,
exposition, proof review and verification code.

\end{document}